\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Conjugacy Classes in Coprime Factorizations of Finite Solvable Groups},
 pdfsubject={Finite group theory},pdfkeywords={Hall subgroups, conjugacy classes, solvable groups, orbit counting, Lean 4},
 pdflang={en},bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\bib}[1]{\item[\hypertarget{ref#1}{\hyperlink{cite#1}{[#1]}}]}
\newcommand{\repo}{https://github.com/CARL-JOSEPH-LEE/solvable-class-numbers}
\newcommand{\original}{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/6a5087e28a1938ff271defe5d413ae118235064c/lean/Conjectures/Kourovka/SolvableCoprimeClassBound.lean}
\newcommand{\revision}{\repo/blob/d4d0cb40f67f7f5f75e7b0eb0996e2d504be6411}
\newcommand{\gb}[3]{\href{\original\#L#1-L#2}{#3}}
\newcommand{\eqproof}[3]{\href{\revision/Paper/Equality.lean\#L#1-L#2}{#3}}
\newcommand{\pproof}[3]{\href{\revision/Paper.lean\#L#1-L#2}{#3}}
\newcommand{\kb}{https://kourovkanotebookorg.wordpress.com/wp-content/uploads/2026/12/21tkt-2.pdf}
\newcommand{\orb}{\mathrm{o}}
\newcommand{\cset}{\mathcal C}
\newcommand{\Ch}{\mathrm{Con}}
\begin{document}
\pdfbookmark[0]{Conjugacy Classes in Coprime Factorizations of Finite Solvable Groups}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{18}{22}\selectfont Conjugacy Classes in Coprime Factorizations\\of Finite Solvable Groups\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
Let a finite solvable group $G$ be the product of subgroups $A$ and $B$ of coprime orders.
Let $k(H)$ count the conjugacy classes of $H$. We prove $k(G)\le k(A)k(B)$, with equality exactly when $G\cong A\times B$.
This proves Reid's $\Ch_\pi^*$ conjecture for finite solvable groups.
For $m\mid |A|$ and $n\mid |B|$ we obtain $k_{mn}(G)\le k_m(A)k_n(B)$, where $k_r$ counts classes of elements of order $r$. Pyber's Sylow product bound follows for solvable groups.
We count orbits of pairs in which each point is fixed by the group element labelling the other.
When we factor out an abelian normal subgroup contained in one factor, we take differences on the other side between equally labelled points in the same subgroup orbit.
Both local orbit counts stay fixed, while the global count can only increase.
The proofs are formalized in Lean~4.
\end{abstract}

\section{The class number problem}\label{sec:intro}
How many conjugacy classes can a finite group $G$ have if $G=AB$ for subgroups $A$ and $B$?
Write $k(H)$ for the number of conjugacy classes of a finite group $H$. In the direct product the answer is $k(A)k(B)$.
Even a unique expression $g=ab$ need not make this an upper bound.
In response to Kazarin's Problem~11.43 in the \emph{Kourovka Notebook}, Sangroniz gave a dihedral group of order $60$ with $18$ classes, factored by subgroups of orders $6$ and $10$ with just $3$ and $4$ classes.\first{1}
Kazarin and Sangroniz then asked whether coprime orders suffice, in \href{\kb\#page=80}{Problem~14.44} of the 1999 issue.

Reid\first{2} asked in addition whether equality characterizes the direct product.
He singled out finite solvable groups, for which both questions remained open.
We answer both questions in this setting.

\begin{theorem}\label{thm:main}
Suppose that a finite solvable group $G$ factors as $G=AB$, where $A$ and $B$ are subgroups of coprime orders. Then
\[
 k(G)\le k(A)k(B),
 \qquad
 k(G)=k(A)k(B)\ \Longleftrightarrow\ G\cong A\times B .
\]
In the equality case the multiplication map $A\times B\to G$ is an isomorphism.
\end{theorem}

Here $A\cap B=1$ and $|G|=|A||B|$, so $A$ and $B$ are complementary Hall subgroups.
Conversely, for any set of primes $\pi$, a Hall $\pi$-subgroup and a Hall $\pi'$-subgroup have coprime orders with product $|G|$ and hence factor $G$.
Such subgroups exist by Hall's theorem.\first{3}
Thus Theorem~\ref{thm:main} says precisely that every finite solvable group is $\Ch_\pi^*$ for every $\pi$, in Reid's notation.

Write $k_r(H)$ for the number of $H$-conjugacy classes of elements of order exactly $r$.
The comparison with the direct product holds for each order separately.

\begin{theorem}\label{thm:order}
Under the hypotheses of Theorem~\ref{thm:main}, if $m\mid |A|$ and $n\mid |B|$, then
\[
 k_{mn}(G)\le k_m(A)k_n(B).
\]
\end{theorem}

Every divisor of $|G|$ has a unique such decomposition.
Thus the total inequality follows by summation, with no cancellation between different orders.
The following consequence of Theorem~\ref{thm:main} answers the solvable case of \href{\kb\#page=83}{Pyber's Problem~14.74}.\refn{1}

\begin{cor}\label{cor:pyber}
For a finite solvable group $G$ and any choice of Sylow $p$-subgroups $P_p$,
\[
 k(G)\le\prod_{p\mid |G|} k(P_p),
\]
where the product runs over primes.
\end{cor}

\Hd{Related work.}
For $N\lhd G$, Nagao\first{4} proved $k(G)\le k(N)k(G/N)$, settling the bound when one factor is normal. Gallagher\first{5} gave a character-theoretic proof.
Vera L\'opez, in joint work with Larrea\first{6} and with Ortiz de Elguea,\first{7} studied the analogous bound for classes of elements whose orders involve only primes from a given set.

Let $\pi$ consist of the primes dividing $|A|$. Reid's Theorem~A\refn{2} gives both assertions of Theorem~\ref{thm:main} if
$G/(O_\pi(G)O_{\pi'}(G))$ has a normal Hall $\pi$-subgroup, where $O_\pi(G)$ is the largest normal $\pi$-subgroup.
His Theorem~F excludes a minimal solvable counterexample of order at most $2000$.

For a Sylow $p$-subgroup $P$ with Hall complement $H$ in a solvable group, Yan's Lemma~2.4\first{8} applied to the identity gives $k(G)\le k(H)\max_{U\le P}k(U)$.
As Yan notes, the dihedral group of order $16$ has seven classes and a subgroup with eight.
Correia\first{9} bounds $k(G)$ by $k(P)$ times the number of $G$-classes of $p'$-elements when an abelian normal $p$-subgroup $A_0$ has $p$-group centralizer and $[P:A_0]$ satisfies a small-index condition.
A separate preprint of Correia\first{10} addresses Problem~14.44 for almost simple groups.
Voskresenskii\first{11} gives a character-free proof of the normal-subgroup bound.
Benesh and Van\first{12} prove Pyber's inequality for symmetric and alternating groups.
Our proof requires solvability and does not settle the unrestricted questions.

\Hd{The obstacle to induction.}
One might use $|G|k(G)=\sum_{g\in G}|C_G(g)|$ and compare the summands.
Reid\refn{2} shows that the putative termwise bound $|C_G(xy)|\le |C_A(x)|\,|C_B(y)|$ can fail for $x\in A$, $y\in B$.
Reid also counts simultaneous conjugacy orbits of commuting $\pi$- and $\pi'$-parts in \href{https://arxiv.org/pdf/0810.5494v1\#page=9}{equation~(2)}.\refn{2}
We extend this count to sets in which several points can carry the same group element as a label. This allows us to distinguish points whose labels coincide in a quotient.
We keep ordinary orbits on one side and differences on the other. Lemma~\ref{lem:loss} explains the direction of the resulting inequality.

\section{Compatible pairs}\label{sec:pairs}
For a finite group $H$ acting on a finite set $W$, write $\orb_H(W)$ for the number of orbits.
Let $X,Y$ be finite left $G$-sets. Give each point a label in $G$ by maps $c\colon X\to G$ and $d\colon Y\to G$ satisfying
\[
 c(gx)=gc(x)g^{-1},\quad c(x)x=x,\qquad
 d(gy)=gd(y)g^{-1},\quad d(y)y=y .
\]
A group element next to a point denotes the action.
We call a pair \emph{compatible} if each label also fixes the other point. Write
\[
 \cset(X,Y)=\{(x,y)\in X\times Y:c(x)y=y,\ d(y)x=x\}.
\]
This set is invariant under the diagonal action of $G$.
The sets $X_A=c^{-1}(A)$ and $Y_B=d^{-1}(B)$ are invariant under $A$ and $B$, respectively.

\begin{theorem}[Orbit comparison]\label{thm:orbit}
Suppose $G=AB$ is finite and solvable. Let $a,b$ be coprime positive integers with $|A|\mid a$ and $|B|\mid b$.
If $c(x)^a=1$ for all $x\in X$ and $d(y)^b=1$ for all $y\in Y$, then
\begin{equation}\label{eq:compare}
  \orb_G(\cset(X,Y))\le \orb_A(X_A)\,\orb_B(Y_B).
\end{equation}
\end{theorem}

In the induction we keep $a,b$ fixed even when the orders of the factors decrease.
We first explain how the theorem yields the bounds in Section~\ref{sec:intro}.

\begin{proof}[Proof of Theorem~\ref{thm:order} from Theorem~\ref{thm:orbit}]
Take $a=|A|$, $b=|B|$. Let $X$ and $Y$ be the sets of elements of $G$ of orders $m$ and $n$, respectively, with conjugation actions and inclusion maps as labels.
Compatibility means commutation. A compatible pair has product of order $mn$ since $\gcd(m,n)=1$.
Conversely, choose integers $s,t$ with $sn+tm=1$.
For $g$ of order $mn$, the powers $g^{sn}$ and $g^{tm}$ commute, multiply to $g$ and have orders dividing $m$ and $n$.
Their orders must be exactly $m,n$ since their product has order $mn$.
Multiplication therefore maps the compatible pairs equivariantly onto the elements of order $mn$.
Each orbit maps onto a conjugacy class. Now apply \eqref{eq:compare} with local counts $k_m(A)$ and $k_n(B)$.
\end{proof}

For the total bound take $a=|A|$, $b=|B|$ and use all $a$-th and $b$-th roots of unity in $G$.
For $sb+ta=1$ the factors in $g=g^{sb}g^{ta}$ commute and satisfy $(g^{sb})^a=(g^{ta})^b=1$ because $g^{ab}=1$. The two local sets are $A$ and $B$.
We will separate off the identity in the second set of roots when we analyze equality.

\Hd{Counting on a fibre.}
For an equivariant map of finite $H$-sets $W\to T$, the orbits over $Ht$ correspond to the $H_t$-orbits in the fibre over $t$.
Every such orbit meets the fibre, and any group element carrying one point of the fibre to another fixes $t$.
We use this observation even when some fibres are empty.

The next identity explains how removing the choice of an origin affects an orbit count.
For an affine action on $W$, take $\delta(u,w)=w-u$ with the induced linear action on the translation space $V$.

\begin{lemma}\label{lem:loss}
Let $W,V$ be finite $H$-sets. Suppose $\delta\colon W\times W\to V$ is equivariant for the diagonal action, and $\delta(u,-)$ is bijective for every $u\in W$.
With $W^h$ denoting the fixed points of $h$,
\[
 |H|\bigl(\orb_H(V)-\orb_H(W)\bigr)
    =\sum_{\substack{h\in H\\ W^h=\varnothing}} |V^h| .
\]
\end{lemma}
\begin{proof}
If $h$ fixes $u$, the bijection $\delta(u,-)$ intertwines the two actions of $h$, so $|W^h|=|V^h|$.
The formula follows by subtracting the two orbit-counting formulas
$|H|\orb_H(W)=\sum_{h\in H}|W^h|$ and its counterpart for $V$.
Indeed, summing stabilizer sizes over each orbit contributes $|H|$.
\end{proof}

\section{Descent through an abelian normal subgroup}\label{sec:descent}
Assume the hypotheses of Theorem~\ref{thm:orbit}.
For $G\ne1$ we can find a nontrivial abelian normal subgroup $N$ contained in one factor.
To see this, take the last nontrivial term $D$ of the derived series.
If $uv\in D$ with $u\in A$ and $v\in B$, the images of $u$ and $v$ modulo $D$ are inverses of coprime orders, hence trivial.
Thus $D=(D\cap A)(D\cap B)$.
As $D$ is abelian, $D\cap A$ consists exactly of the elements of $D$ killed by $a$.
Indeed $(uv)^a=v^a$, which is $1$ only for $v=1$.
Likewise $D\cap B$ is the kernel of the $b$-th power map on $D$.
Both intersections are characteristic in $D$, and at least one is nontrivial.

Interchange $(A,X,c,a)$ and $(B,Y,d,b)$ if necessary so that $N\le A$.
Write bars for images modulo $N$. Then $\bar G=\bar A\bar B$ and $\gcd(|N|,b)=1$.
We will use coprimality twice to choose convenient representatives.

\begin{lemma}\label{lem:average}
Let $N$ be abelian and normal in a finite group $G$, with $\gcd(|N|,b)=1$.
\begin{enumerate}
\item[(i)] If $s,t\in S\le G$, $\bar s=\bar t$ and $s^b=t^b=1$, some $u\in N\cap S$ satisfies $utu^{-1}=s$.
\item[(ii)] Suppose $g^b=1$, $g\in S\le G$, and $g$ preserves an $(N\cap S)$-orbit in a $G$-set. Then $g$ fixes a point of that orbit.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $U=N\cap S$.
On $U$ or any quotient of $U$, written additively, multiplication by $b$ is invertible.
An affine map $T$ with $T^b=1$ has a fixed point
\[
 b^{-1}\sum_{i=0}^{b-1}T^i(0).
\]
Indeed $T(v)=L(v)+w$ carries this mean to the mean of the cyclically shifted list, since the $b$ copies of $w$ contribute $w$ after division.

For (i), use $T(v)=svt^{-1}$ in multiplicative notation.
It is conjugation by $s$ followed by translation by $st^{-1}\in U$.
For (ii), choose a point $z$ in the orbit and identify the orbit with $U/U_z$.
All its $U$-stabilizers coincide since $U$ is abelian.
Hence $g$ normalizes $U_z$, and if $gz=wz$ with $w\in U$, its action on $U/U_z$ sends $vU_z$ to $(gvg^{-1})wU_z$.
Both maps have $b$-th power the identity.
\end{proof}

\Hd{What replaces a point of $Y$.}
On the $A$ side we may take $N$-orbits, since $N$ already acts in the local count.
On the $B$ side that operation would identify points that $B$ need not identify.
Instead, within each $N$-orbit we record the difference between two points carrying the same label.
Specifically, put
\[
 X'=N\backslash X,\qquad
 Y'=N\backslash\{(y,z)\in Y^2:Ny=Nz,\ d(y)=d(z)\},
\]
where $N$ acts diagonally. Write $[y,z]$ for the orbit of $(y,z)$.
Normality of $N$ gives actions of $\bar G$ on $X'$ and $Y'$.
The labels
\[
 c'(Nx)=\overline{c(x)},\qquad d'([y,z])=\overline{d(y)}
\]
are well defined and equivariant. They have the required powers and fix their own points, since $d(y)=d(z)$ fixes both $y$ and $z$.

Let $Y'_O$ be the fibre over $O$ of the map $[y,z]\mapsto Ny$ to $N\backslash Y$.
For every $y\in O$ we have a bijection
\begin{equation}\label{eq:origin}
 \{z\in O:d(z)=d(y)\}\longrightarrow Y'_O,\qquad z\longmapsto[y,z].
\end{equation}
Indeed, translate the first coordinate of a representative to $y$.
Any two such choices differ by an element of $N_y$, which fixes every point of $O$ because $N$ is abelian.

\begin{lemma}\label{lem:local}
The two local orbit counts satisfy
\[
 \orb_A(X_A)=\orb_{\bar A}(X'_{\bar A}),\qquad
 \orb_B(Y_B)=\orb_{\bar B}(Y'_{\bar B}).
\]
\end{lemma}
\begin{proof}
Since $N\le A$, the inverse image of $\bar A$ is $A$. Thus $X'_{\bar A}=N\backslash X_A$, proving the first equality.

The map $B\to\bar B$ is an isomorphism. Compare the two $B$-sets over $N\backslash Y$ one base orbit at a time.
Fix $O=Ny$ and write $K$ for its stabilizer in $B$. The fibres to compare are
\[
 F=O\cap Y_B,\qquad F'=Y'_O\cap Y'_{\bar B}.
\]
If $\overline{d(y)}\notin\bar B$, both are empty, since the projected label is constant on $O$.
Otherwise $F'=Y'_O$ and $\overline{d(y)}$ has a unique lift $t\in B$.
Then $t^b=d(y)^b=1$, so Lemma~\ref{lem:average}(i) with $S=G$ gives an $N$-translate of $y$ labelled $t$.

Thus $F$ consists precisely of the points labelled $t$.
It is a single $C_N(t)$-orbit, since a translation in $N$ preserves that label exactly when it centralizes $t$.
Each $g\in K$ centralizes $t$ by uniqueness of the lift and satisfies $g^b=1$.
Apply Lemma~\ref{lem:average}(ii) with $S=C_G(t)$ to see that $g$ fixes a point of $F$.
By \eqref{eq:origin}, $(u,z)\mapsto[u,z]$ is a difference map from $F\times F$ to $F'$ as in Lemma~\ref{lem:loss}.
Every element of $K$ has a fixed point on $F$, so the two $K$-orbit counts agree.
Summing over representatives of the $B$-orbits on $N\backslash Y$ proves the second equality.
\end{proof}

For the whole group, an element of a fibre stabilizer may have no fixed point.
The sign of the difference in Lemma~\ref{lem:loss} is then decisive.

\begin{lemma}\label{lem:global}
With the preceding labels,
\[
 \orb_G(\cset(X,Y))\le \orb_{\bar G}(\cset(X',Y')).
\]
\end{lemma}
\begin{proof}
Regard both domains as $G$-sets and project them to $(N\backslash X)\times(N\backslash Y)$ by
\[
 (x,y)\longmapsto (Nx,Ny),\qquad (Nx,[y,z])\longmapsto (Nx,Ny).
\]
Fix a base point with stabilizer $J$. If the old fibre is empty its contribution is zero.
Otherwise choose $(x,y)$ in it and set $t=d(y)$. Write $V$ for the new fibre and put
\[
 W=\{z\in Ny:d(z)=t,\ c(x)z=z\},\qquad
 H=J\cap G_x\cap C_G(t).
\]
The subgroup $H$ preserves $W$. It stabilizes $Ny$, centralizes $t$ and, by equivariance at $x$, centralizes $c(x)$.
We claim that the old and new counts over this base orbit are $\orb_H(W)$ and $\orb_H(V)$.

First, every point of the old fibre can be moved by $N$ to some $(x,z)$ with $z\in W$.
Translate its first coordinate to $x$, obtaining $(x,w)$.
Both $d(w)$ and $t$ fix $x$, have $b$-th power one, and have the same image modulo $N$ because $Nw=Ny$.
Lemma~\ref{lem:average}(i) with $S=G_x$ lets us make the labels equal without moving $x$.
An element of $J$ carrying one such normalized pair to another fixes $x$ and centralizes $t$.
This proves the claim for the old fibre.
Applying the same normalization to $j(x,y)$ for each $j\in J$ gives $nj\in H$ for some $n\in N$.
Since $N\le J$, this gives $J=NH$, and the claim for $V$ follows since $N$ acts trivially on $V$.

For $z,w\in W$ set
\[
 \delta(z,w)=(Nx,[z,w]).
\]
This belongs to $V$ since $c(x)$ fixes both points and $t$ fixes $x$.
The map is equivariant for $H$ acting diagonally.
Fix $z\in W$. By \eqref{eq:origin} any point of $V$ has a unique expression $(Nx,[z,w])$ with $w\in Ny$ and $d(w)=t$.
Compatibility gives $[z,c(x)w]=[z,w]$, since $c(x)z=z$.
Injectivity in \eqref{eq:origin} gives $c(x)w=w$, as required.
Thus $\delta(z,-)$ is bijective, and Lemma~\ref{lem:loss} yields $\orb_H(W)\le\orb_H(V)$.
Summing over the base orbits proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orbit}]
Induct on $|G|$. For $G=1$ both sides equal $|X||Y|$.
Otherwise take $N$ as above. The orders of $\bar A$ and $\bar B$ still divide $a$ and $b$.
Lemma~\ref{lem:global}, induction for the smaller solvable group $\bar G$, and Lemma~\ref{lem:local} give
\[
 \orb_G(\cset(X,Y))\le\orb_{\bar G}(\cset(X',Y'))
 \le\orb_{\bar A}(X'_{\bar A})\orb_{\bar B}(Y'_{\bar B})
 =\orb_A(X_A)\orb_B(Y_B).\qedhere
\]
\end{proof}

\section{Equality and conjugacy in the factors}\label{sec:eq}
We say that $A$ controls conjugacy of its elements if any two elements of $A$ conjugate in $G$ are conjugate in $A$.
Here only conjugacy of individual elements is at issue.

\begin{lemma}\label{lem:fusion}
Under the hypotheses of Theorem~\ref{thm:main}, if $k(G)=k(A)k(B)$, then both factors control conjugacy of their elements.
\end{lemma}
\begin{proof}
Set $a=|A|$ and $b=|B|$.
Every class of elements satisfying $x^a=1$ meets $A$.
Indeed, take $X$ to be one such class and $Y$ the set of $b$-th roots of unity, with conjugation actions and inclusion labels.
Since $(x,1)$ is compatible, the left side of \eqref{eq:compare} is positive. Thus $X_A$ cannot be empty.

Now take $X$ to be all $a$-th roots of unity in $G$, and $Y$ to be all \emph{nonidentity} $b$-th roots.
Every class missing $A$ is hit by multiplication on $\cset(X,Y)$.
In fact the commuting decomposition in Section~\ref{sec:pairs} cannot have second component $1$ for such a class.
Thus at most $k(A)(k(B)-1)$ classes miss $A$.
At most $k(A)$ classes meet $A$, with strict inequality if two distinct $A$-classes fuse in $G$.
Equality in the total bound rules this out.
Interchanging the factors proves the claim for $B$.
\end{proof}

By Corollary~1 of Friesen,\first{13} a Hall subgroup of a finite solvable group with this conjugacy property has a normal complement.
For $A$ that complement must be $B$, since $B$ has trivial image in the quotient of order $|A|$.
The same argument makes $A$ normal, so $[A,B]\le A\cap B=1$.
For completeness we give a direct proof for the pair of factors. It uses the same abelian normal subgroup as the orbit comparison.

\begin{prop}\label{prop:central}
Let $G=AB$ be finite and solvable with $\gcd(|A|,|B|)=1$.
If both factors control conjugacy of their elements, then $[A,B]=1$.
\end{prop}
\begin{proof}
We induct on $|G|$, starting with the trivial group.
As in Section~\ref{sec:descent}, after interchanging $A$ and $B$ if necessary, take a nontrivial abelian normal subgroup $N\le A$.
The conjugacy property descends to $\bar A$ because the full inverse image of $\bar A$ is $A$.
Indeed any conjugating element in the quotient lifts to one carrying a chosen representative into $A$.

For $\bar B$, suppose $x,y\in B$ and $\overline{gxg^{-1}}=\bar y$.
By Lemma~\ref{lem:average}(i) with $b=|B|$, the two elements $gxg^{-1}$ and $y$ are conjugate by $N$.
Thus $x$ and $y$ are conjugate in $G$, hence in $B$.
Induction now gives $[\bar A,\bar B]=1$.

Fix $v\in B$. We first show that $v$ centralizes $N$.
For $x\in N$, choose $u\in A$ with $vxv^{-1}=uxu^{-1}$.
Then $u^{-1}v$ centralizes $x$, and
\[
 \overline{(u^{-1}v)^{|A|}}=\bar v^{\,|A|}
\]
because $\bar u$ and $\bar v$ commute.
Since $|A|$ is coprime to the order of $v$, some power of $(u^{-1}v)^{|A|}$ lies in $vN$.
That power centralizes $x$, as does $N$. Hence $v$ centralizes $x$.

For $u\in A$ we have $\overline{uvu^{-1}}=\bar v$.
Lemma~\ref{lem:average}(i) makes $uvu^{-1}$ conjugate to $v$ by $N$.
But $N$ centralizes $v$, so $uvu^{-1}=v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper bound follows from Theorem~\ref{thm:orbit} as in Section~\ref{sec:pairs}.
Equality implies $[A,B]=1$ by Lemma~\ref{lem:fusion} and Proposition~\ref{prop:central}.
Multiplication is then a homomorphism, and it is bijective since $G=AB$ and $A\cap B=1$.
Conversely, conjugacy in a direct product is coordinatewise, so any isomorphism $G\cong A\times B$ gives equality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pyber}]
Induct on the number of prime divisors of $|G|$.
For $G=1$ the empty product is one. Otherwise fix $p\mid |G|$ and take a Hall $p'$-subgroup $H$ by Hall's theorem.\refn{3}
Theorem~\ref{thm:main} gives $k(G)\le k(P_p)k(H)$.
Apply induction to $H$, which is solvable.
For $q\mid |H|$, a Sylow $q$-subgroup of $H$ is Sylow in $G$ since $[G:H]$ is a power of $p$.
It is therefore conjugate to the prescribed $P_q$ and has the same number of classes.
\end{proof}

\section*{Formal proofs}
\addcontentsline{toc}{section}{Formal proofs}
The \href{\repo}{companion repository} contains the Lean~4 sources and the
\href{\revision/Audit.lean\#L1-L45}{axiom audit}.
The links distinguish the author's \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/pull/15274}{Goldbach contribution of 27 December 2026} from the supplementary proofs.
The Goldbach file proves the total upper bound. The equality criterion, the exact-order bound and the Sylow application are in the supplement, which also proves the reverse inequality for the $B$-count in Lemma~\ref{lem:local}.
Hall's existence theorem is also proved in the supplement, using Schur--Zassenhaus in Mathlib. Questions and corrections are welcome via the \href{\repo/issues}{issue tracker}.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}p{.29\linewidth}p{.67\linewidth}@{}}
\toprule
Result & Lean proofs \\ \midrule
Theorem~\ref{thm:main} &
 \gb{1163}{1180}{Class bound}, \eqproof{283}{328}{direct product},
 \eqproof{330}{337}{both assertions}\\
Theorem~\ref{thm:order} &
 \pproof{33}{74}{Exact orders}, \pproof{76}{106}{power decomposition},
 \pproof{108}{132}{class comparison}\\
Corollary~\ref{cor:pyber} &
 \pproof{142}{216}{Hall existence}, \pproof{219}{325}{Sylow iteration}\\
Theorem~\ref{thm:orbit} &
 \gb{418}{461}{Labels}, \gb{998}{1060}{induction}, \gb{1088}{1167}{application to classes}\\
Lemma~\ref{lem:loss} &
 \gb{38}{44}{Orbit formula}, \gb{64}{98}{fixed points and orbit difference}\\
Lemma~\ref{lem:average} &
 \gb{316}{339}{Normal subgroup}, \gb{347}{410}{averaging and its two uses}\\
Lemma~\ref{lem:local} &
 \gb{521}{625}{Quotient labels}, \gb{839}{855}{first factor},
 \gb{895}{994}{second factor}, \pproof{8}{20}{equality}\\
Lemma~\ref{lem:global} &
 \gb{129}{170}{Fibre counts}, \gb{677}{763}{differences},
 \gb{772}{826}{normalization and comparison}\\
Lemma~\ref{lem:fusion} &
 \eqproof{56}{75}{Meeting a Hall factor}, \eqproof{77}{156}{excluding fusion}\\
Proposition~\ref{prop:central} &
 \eqproof{158}{204}{Conjugacy in the quotient}, \eqproof{206}{281}{lifting commutation}\\
\bottomrule
\end{tabular}
\end{center}

\section*{Acknowledgments}
I thank Our Goldbach Community for the research and verification infrastructure, the editors and contributors of the \emph{Kourovka Notebook} for preserving the history of these problems, and the developers of Lean and Mathlib.

\Hd{Use of artificial intelligence.}
OpenAI's Codex, including GPT-6.3 Astra for the original Goldbach proof, carried out most of the mathematical research, literature search, formalization and writing. Independent AI agents reviewed the proofs and exposition. The author takes responsibility for the paper.

\section*{References}
\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.3em}
\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}}
\bib{1} E.~I. Khukhro and V.~D. Mazurov (eds.),
\href{\kb}{\emph{Unsolved Problems in Group Theory. The Kourovka Notebook}},
no.~21, Novosibirsk, 2026. Problems \href{\kb\#page=80}{14.44} and \href{\kb\#page=83}{14.74}, and \href{\kb\#page=266}{archive entry 11.43}.

\bib{2} C. Reid,
\href{https://arxiv.org/abs/0810.5494v1}{A problem in the Kourovka notebook concerning the number of conjugacy classes of a finite group},
arXiv:0810.5494 (2008), \href{https://arxiv.org/pdf/0810.5494v1\#page=3}{pp.~1--4}, \href{https://arxiv.org/pdf/0810.5494v1\#page=7}{Theorem~F} and \href{https://arxiv.org/pdf/0810.5494v1\#page=9}{p.~9, (2)}.

\bib{3} P. Hall, \href{https://doi.org/10.1112/jlms/s1-3.2.98}{A note on soluble groups},
\emph{J. London Math. Soc.} \textbf{3} (1928), 98--105.

\bib{4} H. Nagao,
\href{https://ocu-omu.repo.nii.ac.jp/record/2007889/files/DB-M-013-01-02.pdf\#page=3}{On a conjecture of Brauer for $p$-solvable groups},
\emph{J. Math. Osaka City Univ.} \textbf{13} (1962), 35--38, Lemma~1.

\bib{5} P.~X. Gallagher,
\href{https://doi.org/10.1007/BF01113339}{The number of conjugacy classes in a finite group},
\emph{Math. Z.} \textbf{118} (1970), 175--179.

\bib{6} A. Vera L\'opez and M.~C. Larrea,
\href{https://doi.org/10.1017/S0308210500029395}{On the number of conjugacy classes of $\pi$-elements in a finite group},
\emph{Proc. Roy. Soc. Edinburgh Sect. A} \textbf{107} (1987), 121--132.

\bib{7} A. Vera L\'opez and L. Ortiz de Elguea,
\href{https://doi.org/10.1016/0021-8693(88)90282-7}{On the number of conjugacy classes in a finite group},
\emph{J. Algebra} \textbf{115} (1988), 46--74.

\bib{8} Q. Yan,
\href{https://arxiv.org/abs/2612.03674v1}{An answer to Thompson's question on nilpotent injectors and conjugacy classes},
arXiv:2612.03674 (2026), \href{https://arxiv.org/pdf/2612.03674v1\#page=4}{Lemma~2.4}.

\bib{9} T. Correia,
\href{https://doi.org/10.5281/zenodo.24997954}{A Sylow and prime-to-$p$ conjugacy class bound from an abelian normal $p$-subgroup of small Sylow index and $p$-group centralizer},
Zenodo, 2026.

\bib{10} T. Correia,
\href{https://doi.org/10.5281/zenodo.24990126}{The conjugacy-class inequality for coprime factorizations of finite almost-simple groups},
Zenodo, 2026.

\bib{11} A. Voskresenskii,
\href{https://arxiv.org/abs/2612.50106v1}{Disproof of Sun's disjoint cosets conjecture and eight further machine-verified results on the Kourovka Notebook},
arXiv:2612.50106 (2026), \href{https://arxiv.org/pdf/2612.50106v1\#page=4}{p.~4}.

\bib{12} B. Benesh and C.~T.~S. Van,
\href{https://arxiv.org/abs/1607.06456v1}{Bounds on the number of conjugacy classes of the symmetric and alternating groups},
arXiv:1607.06456 (2016), \href{https://arxiv.org/pdf/1607.06456v1\#page=2}{Theorem~2.5}.

\bib{13} D.~K. Friesen,
\href{https://doi.org/10.1017/S1446788700022837}{Normal complements in finite solvable groups},
\emph{J. Austral. Math. Soc.} \textbf{18} (1974), 262--264, Corollary~1.
\end{list}
\endgroup
\end{document}